\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newcommand{\AuthorName}{\c{C}a\u{g}da\c{s} Uzuno\u{g}lu}
\newcommand{\AuthorAddress}{Istanbul, T\"urkiye}
\newcommand{\AuthorEmail}{cagdasuzunoglu@gmail.com}
\newcommand{\AuthorBackground}{The author is not a professional mathematician and works as a civil engineer.}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\poch}[2]{(#1)_{#2}}
\newcommand{\half}{\tfrac12}
\newcommand{\G}{\Gamma}
\newcommand{\Lc}[1]{L_{#1}}
\DeclareMathOperator{\re}{Re}

\title[Shifted sums and some conjectural series of Z.-W. Sun]{Shifted sums and some conjectural series of Z.-W.\ Sun:\\ three proofs and several partial evaluations}
\author{\AuthorName}
\address{\AuthorAddress}
\email{\AuthorEmail}
\urladdr{https://orcid.org/0009-0003-8467-3658}
\date{1 December 2026}

\begin{document}

\begin{abstract}
We prove three conjectures from Z.-W.\ Sun's list \emph{Various conjectural series identities}
(arXiv:2603.29973): Conjecture~3.9 (a series for $9L_{-3}(4)$ involving second-order harmonic numbers),
Conjecture~3.11 (a series for $\frac{93}{2}\zeta(5)+\pi^{4}\log 2$) and Conjecture~5.1 (two sums of derivatives
of a Gamma quotient, equal to $4\sqrt2\,\pi$ and $-256L_{-8}(2)$). For nine further conjectures of Section~5
of that list we obtain closed forms for the \emph{shifted sums} $\sum_{n\ge0}g(n+a)$ and deduce the first few of
the conjectured derivative sums; the remaining ones are left open. Nothing here requires a new idea: every
proof combines published parametric identities (of Hessami Pilehrood, of K.~C.~Au, of Guillera, and Dougall's
bilateral sums) with the observation that Sun's sums $\sum_k g^{(m)}(k)$ are the Taylor coefficients at $a=0$
of the shifted sum. The proofs were found and checked with the help of AI systems and have not been examined
by a human expert; Section~\ref{sec:ai} describes exactly how they were obtained and what was, and was not,
verified.
\end{abstract}

\maketitle

\section{Introduction}

In \cite{Sun} Z.-W.\ Sun collected 57 conjectural series identities. Many of them have the following shape:
$g$ is an explicit quotient of Gamma functions times a polynomial and an exponential, the value of
$\sum_{k\ge0}g(k)$ is a known (Ramanujan-type or Zeilberger-type) evaluation, and the conjecture gives the
values of $\sum_{k\ge0}g^{(m)}(k)$ for $m=1,2,\dots$; writing out the derivatives produces harmonic numbers
of several orders. Since
\begin{equation}\label{eq:shift}
S(a):=\sum_{n\ge0}g(n+a)\quad\Longrightarrow\quad S^{(m)}(0)=\sum_{k\ge0}g^{(m)}(k)
\end{equation}
whenever the series converges locally uniformly near $a=0$, such a conjecture is a statement about the Taylor
expansion of the shifted sum $S(a)$. In several cases $S(a)$, or the part of it that matters, can be read off
from a parametric identity that is already in the literature. This paper records what we obtained in this way.

Put $H_m^{(r)}=\sum_{j=1}^{m}j^{-r}$, $H_m=H_m^{(1)}$, and for the characters
$\chi_{-3}=\bigl(\tfrac{-3}{\cdot}\bigr)$, $\chi_{-8}=\bigl(\tfrac{-8}{\cdot}\bigr)$ let
$\Lc{-3}(s)=\sum_{n\ge1}\chi_{-3}(n)n^{-s}$ and $\Lc{-8}(s)=\sum_{n\ge1}\chi_{-8}(n)n^{-s}$.

\begin{theorem}[{\cite[Conjecture~3.9, eq.~(3.13)]{Sun}}]\label{thm:39}
\begin{equation}\label{eq:39}
\sum_{k=1}^{\infty}\frac{(-27)^{k-1}\Bigl((15k-4)\bigl(9H^{(2)}_{3k-1}-5H^{(2)}_{k-1}\bigr)-\dfrac{18}{3k-1}\Bigr)}
{k^{3}\binom{2k}{k}^{2}\binom{3k}{k}}=9\,\Lc{-3}(4).
\end{equation}
\end{theorem}

\begin{theorem}[{\cite[Conjecture~3.11, eq.~(3.15)]{Sun}}]\label{thm:311}
With $c(x)=21x^{3}-22x^{2}+8x-1$,
\begin{equation}\label{eq:311}
\sum_{k=1}^{\infty}\frac{256^{k}\Bigl(14\,c(k)\bigl(H_{2k-1}-H_{k-1}\bigr)-63k^{2}+44k-8\Bigr)}{k^{7}\binom{2k}{k}^{7}}
=\frac{93}{2}\zeta(5)+\pi^{4}\log 2 .
\end{equation}
\end{theorem}

\begin{theorem}[{\cite[Conjecture~5.1]{Sun}}]\label{thm:51}
For $x>-\frac16$ let
\[
g_{1}(x)=\frac{(10x-1)\,\G(6x+1)}{(2x+1)\,512^{x}\,\G(x+1)\G(2x+1)\G(3x+1)} .
\]
Then
\begin{equation}\label{eq:51}
\sum_{k=0}^{\infty}g_{1}'(k)=4\sqrt2\,\pi\qquad\text{and}\qquad\sum_{k=0}^{\infty}g_{1}''(k)=-256\,\Lc{-8}(2).
\end{equation}
More precisely, for real $x$ in a neighbourhood of $0$,
\begin{equation}\label{eq:51closed}
\sum_{n=0}^{\infty}g_{1}(n+x)=\frac{2\sqrt2}{\pi}\Bigl(2\psi\bigl(3x+\half\bigr)-2\psi\bigl(x+\half\bigr)-Q(x)\Bigr),
\qquad
Q(x)=\sum_{k=1}^{\infty}\frac{\poch{2x}{k}\poch{x}{k}}{k\,\poch{\frac{3x}{2}+\frac14}{k}\poch{\frac{3x}{2}+\frac34}{k}} .
\end{equation}
\end{theorem}

The base identities are $\sum_{k\ge1}(15k-4)(-27)^{k-1}/(k^{3}\binom{2k}{k}^{2}\binom{3k}{k})=\Lc{-3}(2)$
(conjectured by Sun, proved in \cite{HP} and in \cite{GuilleraRogers}),
$\sum_{k\ge1}c(k)256^{k}/(k^{7}\binom{2k}{k}^{7})=\pi^{4}/8$ (conjectured by Guillera, proved by Au
\cite[Example~XI]{Au}) and $\sum_{k\ge0}g_{1}(k)=0$ (conjectured by Sun, proved by Au \cite[Example~XIII]{Au}).

Theorem~\ref{thm:39} is the coefficient of $a^{2}$ in a bivariate identity of Kh.\ and T.\ Hessami Pilehrood
\cite{HP}, of which the base identity is the constant term. Theorem~\ref{thm:311} is the next Laurent
coefficient, at $a=0$, of the one-parameter identity \cite[(4.4)]{Au} from which Au obtained the base identity
as the leading coefficient. Theorem~\ref{thm:51} comes from Au's three-parameter identity
\cite[(5.1)]{Au}: along the line $(a,c,d)=(a,-x,2x)$ its right-hand side tends, as $a\to0^{-}$, to a multiple
of the shifted sum, and the divergent parts of the two other terms cancel, the finite remainder being given by
the classical asymptotic formula for zero-balanced ${}_3F_2$ series.

Section~\ref{sec:partial} contains partial results, obtained by the same method, for Conjectures 5.4, 5.13,
5.14, 5.16, 5.19, 5.24, 5.25, 5.26 and 5.27 of \cite{Sun}; see Theorem~\ref{thm:partial} for the list of
derivative sums that are established and Table~\ref{tab:status} for what remains open.

\subsection*{Status of the results}
The reader should be aware of three limitations, discussed in detail in Section~\ref{sec:ai}.
First, the proofs rely on published identities which we did not re-derive, in particular on
\cite[Lemma~5.1]{Au}, for which \cite{Au} gives a proof sketch. Second, every identity used and every result
stated was checked numerically to at least 15, and usually more than 25, decimal digits by scripts that are
included as ancillary files, but no human mathematician has checked the arguments. Third, our search for
earlier proofs was limited. We also record that \cite[Conjecture~3.10]{Sun}, for which we had found a proof,
turned out to be contained in \cite[eq.~(5.6)]{Raghava}, and it is therefore not included here.

\section{Preliminaries}\label{sec:prelim}

Throughout, $\poch{x}{m}=\G(x+m)/\G(x)$ is the Pochhammer symbol and $\psi=\G'/\G$. We use
\begin{equation}\label{eq:psi}
\psi(\half)-\psi(1)=-2\log 2,\qquad \psi'(\half)=\frac{\pi^{2}}{2},\qquad \psi''(\half)=-14\zeta(3),\qquad
\G(2z)=\frac{2^{2z-1}}{\sqrt\pi}\G(z)\G(z+\half).
\end{equation}

\begin{lemma}\label{lem:ratio}
Let $K\subset\mathbb{C}^{2}$ be compact and such that $\alpha,\beta\notin\{0,-1,-2,\dots\}$ for all
$(\alpha,\beta)\in K$. Then there is a constant $C_K$ such that for all $(\alpha,\beta)\in K$ and all integers $k\ge1$
\[
\left|\frac{\poch{\alpha}{k}}{\poch{\beta}{k}}\right|\le C_K\,k^{\re(\alpha-\beta)},\qquad
\left|\frac{\G(k+\alpha)}{\G(k+\beta)}-k^{\alpha-\beta}\right|\le C_K\,k^{\re(\alpha-\beta)-1}.
\]
\end{lemma}

\begin{proof}
By \cite[5.11.13]{DLMF}, $\G(z+\alpha)/\G(z+\beta)=z^{\alpha-\beta}\bigl(1+O(1/z)\bigr)$ as $z\to+\infty$, and
the implied constant is uniform for $(\alpha,\beta)$ in a compact set. This gives both bounds for $k\ge k_0(K)$;
for the finitely many $k<k_0$ the left-hand sides are continuous functions on $K$.
\end{proof}

\begin{lemma}\label{lem:weier}
Let $u_n$ be analytic on an open set $U\subset\mathbb{C}$ with $\sum_n\sup_{V}|u_n|<\infty$ for every compact
$V\subset U$. Then $u=\sum_nu_n$ is analytic on $U$ and $u^{(m)}=\sum_nu_n^{(m)}$ for every $m\ge0$.
\end{lemma}

This is the Weierstrass theorem on uniformly convergent series of analytic functions. In all applications
below $u_n$ is a Gamma quotient and the hypothesis follows from Lemma~\ref{lem:ratio}. In particular
\eqref{eq:shift} holds for each of the functions $g$ considered in this paper: $g$ extends to an analytic
function on a complex neighbourhood of $[0,\infty)$, and $|g(n+a)|\le C\rho^{n}$ with some $\rho<1$ uniformly
for $a$ in a small disc.

\section{Conjecture 3.9}\label{sec:39}

Let $\zeta(s,\alpha)=\sum_{m\ge0}(m+\alpha)^{-s}$ be the Hurwitz zeta function. The following is
\cite[Theorem~1, eq.~(22)]{HP}; we use it only for $\alpha=\frac13$, $\beta=\frac23$ and real $|a|\le\frac18$,
where the series on the left converges absolutely.

\begin{theorem}[Kh.\ and T.\ Hessami Pilehrood]\label{thm:HP}
\begin{multline}\label{eq:HP}
\frac{1}{\beta-\alpha}\sum_{n\ge0}a^{2n}\bigl(\zeta(2n+2,\alpha)-\zeta(2n+2,\beta)\bigr)\\
=\sum_{n\ge1}\frac{(-1)^{n-1}\poch{1+\alpha-\beta}{n-1}\poch{1+\beta-\alpha}{n-1}\poch{1+2a}{n-1}\poch{1-2a}{n-1}}
{\poch{\alpha+a}{n}\poch{\alpha-a}{n}\poch{\beta+a}{n}\poch{\beta-a}{n}}\\
\times\frac{5n^{2}+3n(\alpha+\beta-2)+2(\alpha-1)(\beta-1)-2a^{2}}{n\binom{2n}{n}} .
\end{multline}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:39}]
Put $\alpha=\frac13$, $\beta=\frac23$, $h=a^{2}$ and
$e_n=(-27)^{n-1}/\bigl(n^{3}\binom{2n}{n}^{2}\binom{3n}{n}\bigr)$.

\emph{The right-hand side.} We have $\poch{1+2a}{n-1}\poch{1-2a}{n-1}=\prod_{m=1}^{n-1}(m^{2}-4h)$ and
\[
\poch{\tfrac13+a}{n}\poch{\tfrac13-a}{n}\poch{\tfrac23+a}{n}\poch{\tfrac23-a}{n}
=\prod_{\substack{1\le m\le 3n-1\\ 3\nmid m}}\Bigl(\frac{m^{2}}{9}-h\Bigr),
\]
and $5n^{2}-3n+\tfrac49-2h=\frac19(15n-4)(3n-1)-2h$.
Moreover $\poch{\frac43}{n-1}=3\poch{\frac13}{n}$, $\poch{\frac23}{n-1}=3\poch{\frac23}{n}/(3n-1)$ and
$\poch{\frac13}{n}\poch{\frac23}{n}=(3n)!/(27^{n}n!)$, so that at $h=0$ the $n$th term of \eqref{eq:HP} equals
\[
\frac{(-1)^{n-1}\,9\,(n-1)!^{2}\,27^{n}\,n!}{(3n-1)\,(3n)!}\cdot\frac{(15n-4)(3n-1)}{9\,n\binom{2n}{n}}
=27\,e_n\,(15n-4),
\]
because $\binom{2n}{n}\binom{3n}{n}=(3n)!/n!^{3}$. Consequently the $n$th term of \eqref{eq:HP} is
\begin{equation}\label{eq:39term}
27\,e_n\Bigl(15n-4-\frac{18h}{3n-1}\Bigr)P_n(h),\qquad
P_n(h)=\prod_{m=1}^{n-1}\Bigl(1-\frac{4h}{m^{2}}\Bigr)\prod_{\substack{1\le m\le 3n-1\\ 3\nmid m}}\Bigl(1-\frac{9h}{m^{2}}\Bigr)^{-1}.
\end{equation}
Since the multiples of $3$ up to $3n-1$ are $3,6,\dots,3(n-1)$,
\[
P_n'(0)=-4H^{(2)}_{n-1}+9\Bigl(H^{(2)}_{3n-1}-\tfrac19H^{(2)}_{n-1}\Bigr)=9H^{(2)}_{3n-1}-5H^{(2)}_{n-1},
\]
and the coefficient of $h$ in \eqref{eq:39term} is $27$ times the $n$th summand of \eqref{eq:39}.

\emph{Analyticity in $h$.} Let $h$ be complex with $|h|\le\frac1{16}$. Then
$|1-4h/m^{2}|\le 1+\frac{1}{4m^{2}}$ and $|1-9h/m^{2}|\ge 1-\frac{9}{16m^{2}}>0$, hence
\[
|P_n(h)|\le\prod_{m\ge1}\Bigl(1+\frac{1}{4m^{2}}\Bigr)\prod_{m\ge1}\Bigl(1-\frac{9}{16m^{2}}\Bigr)^{-1}
=\frac{\sinh(\pi/2)}{\pi/2}\cdot\frac{3\pi/4}{\sin(3\pi/4)}<5 .
\]
From $\binom{2n}{n}\ge 4^{n}/(2n)$ and $\binom{3n}{n}\ge(27/4)^{n}/(3n+1)$ (the latter because
$\binom{3n}{n}2^{-n}$ is the largest of the $3n+1$ terms of $(1+\frac12)^{3n}$) we get
$|e_n|\le 4(3n+1)/(27n\,4^{n})\le 4^{-n}$. Thus the $n$th term of \eqref{eq:HP} is bounded by
$27\cdot 4^{-n}\cdot 16n\cdot 5$ on the disc $|h|\le\frac1{16}$, and by Lemma~\ref{lem:weier} the right-hand side
of \eqref{eq:HP} is an analytic function of $h$ there, whose Taylor coefficients are obtained term by term.

\emph{The left-hand side} is $3\sum_{n\ge0}h^{n}\bigl(\zeta(2n+2,\frac13)-\zeta(2n+2,\frac23)\bigr)$, a power
series in $h$ with radius of convergence $\frac19$. Its coefficient of $h$ is
$3\bigl(\zeta(4,\frac13)-\zeta(4,\frac23)\bigr)=3\cdot 3^{4}\,\Lc{-3}(4)=243\,\Lc{-3}(4)$.

\emph{Conclusion.} By Theorem~\ref{thm:HP} the two analytic functions of $h$ agree for real
$h\in[0,\frac1{64}]$, hence on the whole disc, and their coefficients of $h$ agree:
$27\cdot(\text{left side of \eqref{eq:39}})=243\,\Lc{-3}(4)$.
\end{proof}

\begin{remark}\label{rem:HP}
The proof of Theorem~\ref{thm:HP} in \cite{HP} is by a Markov--WZ pair. As a safeguard we re-verified that pair
symbolically (a polynomial identity in the five variables $n,k,\alpha,\beta,a$), checked that for
$\alpha=\frac13$, $\beta=\frac23$, $|a|\le\frac18$ the two boundary terms of the telescoping tend to $0$, and
confirmed \eqref{eq:HP} numerically to more than 70 digits at five parameter points; see the ancillary file
\texttt{verify\_39.py}. The constant term of \eqref{eq:39term} gives the base identity
$\sum_n e_n(15n-4)=\Lc{-3}(2)$, as already noted in \cite{HP}; the coefficient of $h$ does not seem to have
been extracted before.
\end{remark}

\section{Conjecture 3.11}\label{sec:311}

Following \cite[Remark~3.11]{Sun} let
\[
f(x)=2c(x)\,256^{x-1}\frac{\G(x)^{14}}{\G(2x)^{7}},\qquad c(x)=21x^{3}-22x^{2}+8x-1 .
\]
Since $\G(k)^{2}/\G(2k)=2/\bigl(k\binom{2k}{k}\bigr)$, we have
$f(k)=c(k)256^{k}/\bigl(k^{7}\binom{2k}{k}^{7}\bigr)$, and
\[
f'(k)=f(k)\Bigl(\frac{c'(k)}{c(k)}+8\log2-14\bigl(H_{2k-1}-H_{k-1}\bigr)\Bigr),\qquad c'(k)=63k^{2}-44k+8 .
\]
Hence the
$k$th summand of \eqref{eq:311} equals $8\log 2\cdot f(k)-f'(k)$, and as $\sum_{k\ge1}f(k)=\pi^{4}/8$
\cite[(4.2)]{Au}, Theorem~\ref{thm:311} is equivalent to
\begin{equation}\label{eq:311equiv}
\sum_{k=1}^{\infty}f'(k)=-\frac{93}{2}\zeta(5).
\end{equation}

\subsection{Au's identity}
For $a$ in a punctured neighbourhood of $0$, \cite[(4.4)]{Au} states that
\begin{equation}\label{eq:Au44}
L_1(a)-\frac{8}{a}\,\Theta(a)\,T(a)=R(a),
\end{equation}
where
\begin{align*}
L_1(a)&=\sum_{k\ge0}\frac{-32(6a+4k+3)\poch{a+\half}{k}\poch{a+1}{k}^{4}\poch{4a+1}{k}}
{(2a-2k-1)(2a+k+1)(4a+2k+1)^{4}\poch{\half-a}{k}\poch{2a+\half}{k}^{4}\poch{2a+1}{k}},\\
\Theta(a)&=\frac{\G(\half-a)\G(2a+\half)^{4}\G(2a+1)}{\G(a+\half)\G(a+1)^{4}\G(4a+1)},\qquad
T(a)=\sum_{k\ge0}\frac{(3a+2k+1)\poch{a+\half}{k}^{3}\poch{a+1}{k}}{(4a+2k+1)^{3}\poch{2a+\half}{k}^{3}\poch{2a+1}{k}},\\
R(a)&=-\frac1a\sum_{n\ge1}\frac{2^{3-8n}\,c(n+2a)\,\poch{2a+1}{n}^{6}\poch{4a+1}{2n}}{(2a+n)^{7}\poch{2a+\half}{n}^{8}} .
\end{align*}
(The polynomial in the numerator of $R$ is written out in \cite{Au}; it is $c(n+2a)$.)
We also need the evaluation \cite[Examples~X and~XV]{Au}
\begin{equation}\label{eq:AuXV}
\sum_{k\ge0}\frac{8(4k+3)\poch{1}{k}^{4}}{(k+1)(2k+1)^{5}\poch{\half}{k}^{4}}=2\bigl(93\zeta(5)-7\pi^{2}\zeta(3)\bigr),
\qquad\text{that is,}\qquad L_1(0)=8\bigl(93\zeta(5)-7\pi^{2}\zeta(3)\bigr).
\end{equation}

\begin{lemma}\label{lem:311an}
$L_1$ and $T$ are analytic in $|a|<\frac18$, and $T'(0)$ is obtained by differentiating term by term.
The function $S(x)=\sum_{n\ge1}f(n+x)$ is analytic in $|x|<\frac14$, $S'(0)=\sum_{k\ge1}f'(k)$, and
\begin{equation}\label{eq:RS}
R(a)=-\frac{8}{a}\,E(a)\,S(2a),\qquad E(a)=\frac{2^{16a}}{\pi^{4}}\cdot\frac{\G(2a+\half)^{8}}{\G(2a+1)^{6}\G(4a+1)} .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ratio}, uniformly for $|a|\le\frac18-\varepsilon$, the Pochhammer quotient in the $k$th term of $L_1$ is
$O(k^{2})$ (the exponent is $(a+\half)+4(a+1)+(4a+1)-(\half-a)-4(2a+\half)-(2a+1)=2$), so the term is $O(k^{-3})$;
the Pochhammer quotient in the $k$th term of $T$ is $O(k^{-4\re a})$, so the term is $O(k^{-2-4\re a})=O(k^{-3/2})$.
None of the denominators vanishes for $|a|<\frac18$. Lemma~\ref{lem:weier} gives the first statement.
For the second, put $y=n+2a$. Then $\poch{2a+1}{n}=\G(y+1)/\G(2a+1)$, $\poch{4a+1}{2n}=\G(2y+1)/\G(4a+1)$ and,
by the duplication formula in \eqref{eq:psi}, $\poch{2a+\half}{n}=\sqrt\pi\,2^{1-2y}\G(2y)/\bigl(\G(y)\G(2a+\half)\bigr)$.
Substituting,
\[
\frac{2^{3-8n}c(y)\poch{2a+1}{n}^{6}\poch{4a+1}{2n}}{y^{7}\poch{2a+\half}{n}^{8}}
=\frac{\G(2a+\half)^{8}}{\pi^{4}\G(2a+1)^{6}\G(4a+1)}\cdot 2^{-4-8n+16y}\,\frac{c(y)\G(y)^{14}}{\G(2y)^{7}}
=8\,E(a)\,f(y),
\]
since $c(y)\G(y)^{14}/\G(2y)^{7}=2^{7-8y}f(y)$ and $16y-8n-8y=16a$. This is \eqref{eq:RS}. Finally
$f(n+x)=O(64^{-n})$ uniformly for $|x|\le\frac14-\varepsilon$ by Stirling's formula, so
Lemma~\ref{lem:weier} applies to $S$.
\end{proof}

\begin{lemma}\label{lem:Tprime}
$T(0)=\dfrac{\pi^{2}}{8}$ and $T'(0)=-7\zeta(3)-\dfrac{\pi^{2}}{2}\log 2$.
\end{lemma}

\begin{proof}
The $k$th term $t_k(a)$ of $T$ satisfies $t_k(0)=(2k+1)^{-2}$, whence $T(0)=\pi^{2}/8$, and
with $O_k:=\sum_{j=0}^{k-1}\frac{2}{2j+1}$,
\[
\frac{t_k'(0)}{t_k(0)}=\frac{3}{2k+1}-\frac{12}{2k+1}+(3-6)\sum_{j<k}\frac{1}{j+\half}+(1-2)\sum_{j<k}\frac{1}{j+1}
=-\frac{9}{2k+1}-3O_k-H_k .
\]
Therefore
\begin{equation}\label{eq:Tp}
T'(0)=-9\sum_{k\ge0}\frac{1}{(2k+1)^{3}}-3\sum_{k\ge1}\frac{O_k}{(2k+1)^{2}}-\sum_{k\ge1}\frac{H_k}{(2k+1)^{2}} .
\end{equation}
The first sum is $\frac78\zeta(3)$. The other two are classical linear Euler sums:
\begin{equation}\label{eq:euler}
\sum_{k\ge1}\frac{O_k}{(2k+1)^{2}}=-\frac78\zeta(3)+\frac{\pi^{2}}{4}\log2,\qquad
\sum_{k\ge1}\frac{H_k}{(2k+1)^{2}}=\frac74\zeta(3)-\frac{\pi^{2}}{4}\log2 .
\end{equation}
Indeed, the first is $2t(2,1)$, where $t(2,1)=\sum_{n>m\ge1,\ n,m\ \mathrm{odd}}n^{-2}m^{-1}
=-\frac12t(3)+t(2)\log2$ with $t(s)=(1-2^{-s})\zeta(s)$ \cite[(1.8)]{Hoffman}. For the second, write
$H_k=\sum_{m<n,\ m\ \mathrm{even}}2/m$ with $n=2k+1$; then
\begin{gather*}
\sum_{k\ge1}\frac{H_k}{(2k+1)^{2}}=2\Bigl(\sum_{n\ \mathrm{odd}}\frac{H_{n-1}}{n^{2}}-t(2,1)\Bigr),\\
\sum_{n\ \mathrm{odd}}\frac{H_{n-1}}{n^{2}}=\frac12\Bigl(\sum_{n\ge1}\frac{H_{n-1}}{n^{2}}-\sum_{n\ge1}\frac{(-1)^{n}H_{n-1}}{n^{2}}\Bigr)
=\frac12\Bigl(\zeta(3)-\frac{\zeta(3)}{8}\Bigr),
\end{gather*}
by Euler's $\sum_nH_{n-1}/n^{2}=\zeta(3)$ and the classical
$\sum_{n}(-1)^{n}H_n/n^{2}=-\frac58\zeta(3)$ \cite{FlajoletSalvy}. Inserting \eqref{eq:euler} in \eqref{eq:Tp},
\[
T'(0)=\Bigl(-\frac{63}{8}+\frac{21}{8}-\frac{14}{8}\Bigr)\zeta(3)+\Bigl(-\frac34+\frac14\Bigr)\pi^{2}\log2
=-7\zeta(3)-\frac{\pi^{2}}{2}\log2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:311}]
By \eqref{eq:psi}, $\Theta(0)=\pi^{2}$ and
$\Theta'(0)/\Theta(0)=6\psi(\half)-6\psi(1)=-12\log2$; similarly $E(0)=1$ and
$E'(0)=16\log2+16\psi(\half)-16\psi(1)=-16\log2$. By Lemma~\ref{lem:311an} both sides of \eqref{eq:Au44}
are meromorphic near $a=0$ with at most a simple pole, and
\begin{align*}
-\frac8a\Theta(a)T(a)&=-\frac{8\pi^{2}T(0)}{a}-8\pi^{2}\bigl(T'(0)-12\log2\cdot T(0)\bigr)+O(a),\\
R(a)&=-\frac{8S(0)}{a}-8\bigl(2S'(0)-16\log2\cdot S(0)\bigr)+O(a).
\end{align*}
Comparing the coefficients of $a^{-1}$ gives $S(0)=\pi^{2}T(0)=\pi^{4}/8$ (this is Au's proof of the base
identity). Comparing the constant terms and using $T(0)=\pi^{2}/8$, $S(0)=\pi^{4}/8$,
\[
L_1(0)-8\pi^{2}T'(0)+12\pi^{4}\log2=-16S'(0)+16\pi^{4}\log2 ,
\]
that is, $16\,S'(0)=4\pi^{4}\log2-L_1(0)+8\pi^{2}T'(0)$.
By \eqref{eq:AuXV} and Lemma~\ref{lem:Tprime} the right-hand side is
$4\pi^{4}\log2-744\zeta(5)+56\pi^{2}\zeta(3)-56\pi^{2}\zeta(3)-4\pi^{4}\log2=-744\zeta(5)$.
Hence $S'(0)=-\frac{93}{2}\zeta(5)$, which is \eqref{eq:311equiv}.
\end{proof}

\section{Conjecture 5.1}\label{sec:51}

\subsection{The ingredients}
The first ingredient is \cite[Example~XIII, eq.~(5.1) and Lemma~5.1]{Au}: for $a,c,d$ in a neighbourhood of $0$
with $\re a<0$, and $s=a+c+2d+\half$,
\begin{multline}\label{eq:Au51}
\sum_{k\ge0}\frac{2^{-2k}\poch{s}{2k}}{\poch{d+1}{k}\poch{c+d+1}{k}}\\
=L-\frac14\sum_{n\ge0}\frac{2^{-3n}\,P\,\poch{\half-a-c}{n}\poch{s}{3n}}
{(d+2n+1)(2a-2c+2n+1)\poch{d+1}{2n}\poch{a-c+\half}{n}\poch{c+d+1}{n}},
\end{multline}
where $P=4a^{2}+8ac+8ad+8an+4c^{2}+24cd+40cn+16c+16d^{2}+40dn+12d+20n^{2}+8n-1$ and
\begin{equation}\label{eq:AuL}
L=2^{-a+c+2d-\frac12}\,\frac{\G(-a)\G(d+1)\G(a-c+\half)\G(c+d+1)}{\sqrt\pi\,\G(-a-c+\half)\G(s)} .
\end{equation}
The second ingredient is the asymptotic formula for zero-balanced ${}_3F_2$ series, due to Ramanujan and
proved by Evans and Stanton \cite{EvansStanton} (see also \cite{Berndt}); we quote it from the survey
\cite[eqs.~(1.3), (1.4), (5.2), (5.7)]{BuhringSrivastava} in the case of a numerator parameter equal to $1$:
if $a_1+a_2+1=b_1+b_2$, then
\begin{equation}\label{eq:ES}
\sum_{k\ge0}\Bigl(\frac{\G(k+a_1)\G(k+a_2)}{\G(k+b_1)\G(k+b_2)}-\frac{1}{k+1}\Bigr)
=2\psi(1)-\psi(a_1)-\psi(a_2)+\sum_{k\ge1}\frac{\poch{b_1-1}{k}\poch{b_2-1}{k}}{k\,\poch{a_1}{k}\poch{a_2}{k}} .
\end{equation}

\subsection{Specialisation}
Fix a real $x$ with $|x|$ small and put $c=-x$, $d=2x$, so that $s=a+3x+\half$. Write \eqref{eq:Au51} as
$\Phi(a)=L(a)-\frac14N(a)$.

\begin{lemma}\label{lem:N}
$N$ is continuous at $a=0$ and
\[
N(0)=\kappa(x)\sum_{n\ge0}g_1(n+x),\qquad \kappa(x)=\frac{\sqrt\pi\,8^{x}\,\G(x+1)\G(2x+1)}{\G(3x+\half)} .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ratio} and Stirling's formula the $n$th term of $N(a)$ is $O\bigl(n^{C}(27/32)^{n}\bigr)$
uniformly for $|a|\le\varepsilon$, which gives continuity. At $a=0$ and with $y=n+x$ one finds
$P=20y^{2}+8y-1=(10y-1)(2y+1)$, the factors $\poch{\half+x}{n}$ cancel, and
$(d+2n+1)(2a-2c+2n+1)=(2y+1)^{2}$. Thus the $n$th term is
\[
\frac{2^{-3n}(10y-1)\poch{3x+\half}{3n}}{(2y+1)\poch{2x+1}{2n}\poch{x+1}{n}}
=\frac{2^{-3n}(10y-1)\,\G(3y+\half)}{(2y+1)\G(2y+1)\G(y+1)}\cdot\frac{\G(2x+1)\G(x+1)}{\G(3x+\half)} .
\]
On the other hand $\G(6y+1)=2^{6y}\G(3y+\half)\G(3y+1)/\sqrt\pi$ by \eqref{eq:psi}, so
$g_1(y)=2^{-3y}(10y-1)\G(3y+\half)/\bigl(\sqrt\pi(2y+1)\G(y+1)\G(2y+1)\bigr)$, and the $n$th term is
$\kappa(x)g_1(y)$.
\end{proof}

\begin{lemma}\label{lem:bridge}
Let $a_1=\frac{3x}{2}+\frac14$, $a_2=\frac{3x}{2}+\frac34$ and
$A_0=2^{3x-\frac12}\G(2x+1)\G(x+1)/\bigl(\sqrt\pi\,\G(3x+\half)\bigr)$. As $a\to0^{-}$,
\begin{align}
\Phi(a)&=A_0\Bigl(-\frac1a+\psi(1)-\log2+\psi(3x+\half)-\psi(a_1)-\psi(a_2)+Q(x)\Bigr)+o(1),\label{eq:Phi}\\
L(a)&=A_0\Bigl(-\frac1a+\psi(1)+\log2-2\psi(x+\half)+\psi(3x+\half)\Bigr)+o(1).\label{eq:Lexp}
\end{align}
\end{lemma}

\begin{proof}
\eqref{eq:Lexp} follows from \eqref{eq:AuL} with $\G(-a)=-\frac1a+\psi(1)+O(a)$ and the logarithmic derivative
at $a=0$ of the remaining factors, whose value at $a=0$ is $A_0$.

For \eqref{eq:Phi} note that $2^{-2k}\poch{s}{2k}=\poch{\frac s2}{k}\poch{\frac s2+\half}{k}$, so
\begin{gather*}
\Phi(a)=A(a)\sum_{k\ge0}v_k(a),\qquad v_k(a)=\frac{\G(k+\frac s2)\G(k+\frac s2+\half)}{\G(k+2x+1)\G(k+x+1)},\\
A(a)=\frac{\G(2x+1)\G(x+1)}{\G(\frac s2)\G(\frac s2+\half)}=\frac{2^{s-1}\G(2x+1)\G(x+1)}{\sqrt\pi\,\G(s)} .
\end{gather*}
Here $A(a)=A_0\bigl(1+a(\log2-\psi(3x+\half))+O(a^{2})\bigr)$. Let $w_k(a)=\G(k+1)/\G(k+2-a)$. By Gauss's
summation theorem, for $a<0$,
\[
\sum_{k\ge0}w_k(a)=\frac{1}{\G(2-a)}\,{}_2F_1(1,1;2-a;1)=\frac{\G(-a)}{\G(1-a)^{2}}=-\frac1a-\psi(1)+O(a).
\]
By Lemma~\ref{lem:ratio}, uniformly for $a\in[-\frac14,0]$, both $v_k(a)$ and $w_k(a)$ equal
$k^{a-1}+O(k^{a-2})$ (for $v_k$ the exponent is $s+\half-3x-2=a-1$), so $|v_k(a)-w_k(a)|\le Ck^{-2}$. By
dominated convergence and \eqref{eq:ES} with $b_1=2x+1$, $b_2=x+1$ (note $a_1+a_2+1=b_1+b_2$),
\[
\lim_{a\to0^{-}}\sum_{k\ge0}\bigl(v_k(a)-w_k(a)\bigr)=\sum_{k\ge0}\Bigl(v_k(0)-\frac{1}{k+1}\Bigr)
=2\psi(1)-\psi(a_1)-\psi(a_2)+Q(x).
\]
Hence $\sum_kv_k(a)=-\frac1a+\psi(1)-\psi(a_1)-\psi(a_2)+Q(x)+o(1)$, and multiplying by $A(a)$ gives \eqref{eq:Phi}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:51closed}]
Let $a\to0^{-}$ in $N(a)=4\bigl(L(a)-\Phi(a)\bigr)$. By Lemmas~\ref{lem:N} and~\ref{lem:bridge},
\[
\kappa(x)\sum_{n\ge0}g_1(n+x)=4A_0\bigl(2\log2-2\psi(x+\half)+\psi(a_1)+\psi(a_2)-Q(x)\bigr).
\]
Now $4A_0/\kappa(x)=4\cdot2^{-1/2}/\pi=2\sqrt2/\pi$, and
$\psi(a_1)+\psi(a_2)=2\psi(3x+\half)-2\log2$ by the duplication formula. This is \eqref{eq:51closed}.
\end{proof}

\subsection{The two derivatives}
By Lemma~\ref{lem:ratio} the $k$th term of $Q$,
\[
\frac{2x^{2}\,\poch{2x+1}{k-1}\poch{x+1}{k-1}}{k\,\poch{a_1}{k}\poch{a_2}{k}},
\]
is $x^{2}\,O(k^{-2})$ uniformly for
complex $|x|\le\varepsilon$, so $Q$ is analytic near $0$, $Q(0)=Q'(0)=0$ and
\begin{equation}\label{eq:Qpp}
Q''(0)=4\sum_{k\ge1}\frac{(k-1)!^{2}}{k\,\poch{\frac14}{k}\poch{\frac34}{k}}=4K,\qquad
K:=\sum_{k\ge1}\frac{64^{k}}{k^{3}\binom{2k}{k}\binom{4k}{2k}},
\end{equation}
because $\poch{\frac14}{k}\poch{\frac34}{k}=(4k)!/\bigl(64^{k}(2k)!\bigr)$. Both sides of \eqref{eq:51closed}
are analytic near $x=0$ (Lemma~\ref{lem:weier} for the left side), so the identity, proved for small real $x$, may be
differentiated. With \eqref{eq:psi} and \eqref{eq:shift},
\begin{align*}
\sum_{k\ge0}g_1'(k)&=\frac{2\sqrt2}{\pi}\bigl(6-2\bigr)\psi'(\half)=4\sqrt2\,\pi,\\
\sum_{k\ge0}g_1''(k)&=\frac{2\sqrt2}{\pi}\bigl((18-2)\psi''(\half)-4K\bigr)=\frac{2\sqrt2}{\pi}\bigl(-224\zeta(3)-4K\bigr).
\end{align*}
The first is the first half of \eqref{eq:51}; the second half follows from the next lemma, since
$\frac{2\sqrt2}{\pi}\cdot(-64\sqrt2\,\pi)\Lc{-8}(2)=-256\Lc{-8}(2)$.

\begin{lemma}\label{lem:K}
$K=16\sqrt2\,\pi\,\Lc{-8}(2)-56\,\zeta(3)$.
\end{lemma}

\begin{proof}
Since $1/\binom{4k}{2k}=2k\,B(2k,2k+1)=k\int_0^1\bigl(t(1-t)\bigr)^{2k-1}dt$ (average the two Beta integrals
$B(2k,2k+1)=B(2k+1,2k)$), and $\sum_{k\ge1}(2z)^{2k}/\bigl(k^{2}\binom{2k}{k}\bigr)=2\arcsin^{2}z$ for $|z|\le1$,
monotone convergence gives
\[
K=\int_0^1\frac{1}{t(1-t)}\sum_{k\ge1}\frac{\bigl(8t(1-t)\bigr)^{2k}}{k^{2}\binom{2k}{k}}\,dt
=4\int_0^{1/2}\frac{\arcsin^{2}\bigl(4t(1-t)\bigr)}{t(1-t)}\,dt .
\]
Substitute $4t(1-t)=\sin\theta$ and then $\theta=\frac\pi2-2\varphi$; using $\sqrt{1-\sin\theta}=\sqrt2\sin\varphi$,
$\sin\theta=1-2\sin^{2}\varphi$ and $\cos\theta=2\sin\varphi\cos\varphi$ one obtains
\[
K=4\int_0^{\pi/2}\frac{\theta^{2}\cos\theta}{\sin\theta\sqrt{1-\sin\theta}}\,d\theta=8\sqrt2\,J,\qquad
J=\int_0^{\pi/4}\frac{(\frac\pi2-2\varphi)^{2}\cos\varphi}{1-2\sin^{2}\varphi}\,d\varphi .
\]
Let $\Lambda(\varphi)=\log\frac{1+\sqrt2\sin\varphi}{1-\sqrt2\sin\varphi}$, so that
$\Lambda'(\varphi)=2\sqrt2\cos\varphi/(1-2\sin^{2}\varphi)$. Integrating by parts (the boundary terms vanish),
$J=\sqrt2\int_0^{\pi/4}(\frac\pi2-2\varphi)\Lambda(\varphi)\,d\varphi$. From
$\sum_{n\ \mathrm{odd}}\cos(n\theta)/n=\frac12\log|\cot\frac\theta2|$ we get, for $0\le\varphi<\frac\pi4$, the
Fourier sine series
\[
4\sum_{n\ \mathrm{odd}}\frac{\sin(n\pi/4)\sin(n\varphi)}{n}
=\log\frac{\tan(\frac\pi8+\frac\varphi2)}{\tan(\frac\pi8-\frac\varphi2)}
=\log\frac{\sin\frac\pi4+\sin\varphi}{\sin\frac\pi4-\sin\varphi}=\Lambda(\varphi),
\]
which converges in $L^{2}(0,\pi)$ and may therefore be integrated term by term against the bounded function
$(\frac\pi2-2\varphi)\mathbf 1_{[0,\pi/4]}$. Since
$\int_0^{\pi/4}(\frac\pi2-2\varphi)\sin(n\varphi)\,d\varphi=\frac{\pi}{2n}-\frac{2\sin(n\pi/4)}{n^{2}}$,
\[
J=4\sqrt2\sum_{n\ \mathrm{odd}}\Bigl(\frac{\pi\sin(n\pi/4)}{2n^{2}}-\frac{2\sin^{2}(n\pi/4)}{n^{3}}\Bigr)
=2\pi\,\Lc{-8}(2)-\frac{7}{\sqrt2}\zeta(3),
\]
because for odd $n$ we have $\sin(n\pi/4)=\chi_{-8}(n)/\sqrt2$ and $\sin^{2}(n\pi/4)=\frac12$, and
$\sum_{n\ \mathrm{odd}}n^{-3}=\frac78\zeta(3)$. Finally $K=8\sqrt2J$.
\end{proof}

\begin{remark}\label{rem:51}
(i) The proof of \eqref{eq:AuL} in \cite[Lemma~5.1]{Au} is a sketch (a two-dimensional Laplace-method argument).
We checked each displayed step of the sketch numerically, and the statement of the lemma itself directly:
with $F$ as in \cite[Example~XIII]{Au} and the normalisation of \eqref{eq:Au51}, the quantity
$\sum_kF(n,k)$ agrees with \eqref{eq:AuL} to relative accuracy $10^{-27}$ already at $n=400$ at three
parameter points, two of them on the line $(a,-x,2x)$ (the convergence is geometric with ratio $27/32$).
In the arXiv HTML version of \cite{Au} the factor $(1-t_2)$ in the $n$th power of the double integral should
read $(1-t_2)^{2}$; the subsequent formulas of the sketch agree with the corrected exponent. See
\texttt{verify\_lemma51.py}.
(ii) We read \eqref{eq:ES} in \cite{BuhringSrivastava} and did not consult \cite{EvansStanton,Berndt}
directly; \eqref{eq:ES} and the limit \eqref{eq:Phi} were also confirmed numerically
(\texttt{verify\_zero\_balanced.py}).
(iii) The closed form \eqref{eq:51closed} was confirmed to 35 digits at four values of $x$, and it gives
$\sum_ng_1(n)=0$ at $x=0$.
\end{remark}

\section{Partial results for nine conjectures of Section 5 of \cite{Sun}}\label{sec:partial}

In this section $g_{j}$ denotes the function of \cite[Conjecture~5.$j$]{Sun} and $S_j(a)=\sum_{n\ge0}g_j(n+a)$:
\begin{gather*}
g_{13}(x)=\frac{e^{\pi ix}(20x^{2}+8x+1)\G(2x+1)^{5}}{4096^{x}\,\G(x+1)^{10}},\qquad
g_{16}(x)=\frac{(120x^{2}+34x+3)\G(2x+1)^{2}\G(4x+1)}{2^{16x}\,\G(x+1)^{8}},\\
g_{14}(x)=\frac{e^{\pi ix}(820x^{2}+180x+13)\G(2x+1)^{5}}{2^{20x}\,\G(x+1)^{10}},\qquad
g_{27}(x)=\frac{Q(x)\G(2x+1)^{6}\G(4x+1)}{2^{32x}\,\G(x+1)^{16}},\\
g_{26}(x)=\frac{e^{\pi ix}P(x)\G(2x+1)^{4}\G(3x+1)\G(4x+1)}{2^{24x}\,\G(x+1)^{15}},
\end{gather*}
with $P(x)=4528x^{4}+3180x^{3}+972x^{2}+147x+9$ and $Q(x)=43680x^{4}+20632x^{3}+4340x^{2}+466x+21$.
We write $\Sigma_j^{(m)}=\sum_{k\ge0}g_j^{(m)}(k)$.

\begin{theorem}\label{thm:partial}
The following parts of Conjectures 5.13, 5.14, 5.16, 5.26 and 5.27 of \cite{Sun} hold:
\begin{align*}
\Sigma_{13}^{(2)}&=-16, & \Sigma_{13}^{(3)}&=-32\pi i, & \Sigma_{13}^{(4)}&=256\pi^{2};\\
\Sigma_{14}^{(2)}&=-768, & \Sigma_{14}^{(3)}&=-2048\pi i, & \Sigma_{14}^{(4)}&=43008\pi^{2};\\
\Sigma_{16}^{(1)}&=\Sigma_{16}^{(3)}=0, & \Sigma_{16}^{(2)}&=-64, & \Sigma_{16}^{(4)}&=2560\pi^{2};\\
\Sigma_{26}^{(1)}&=\frac{768i}{\pi^{3}},\quad \Sigma_{26}^{(2)}=-\frac{1536}{\pi^{2}}, & \Sigma_{26}^{(3)}&=-\frac{3072i}{\pi}, & \Sigma_{26}^{(4)}&=12288;\\
\Sigma_{27}^{(1)}&=\Sigma_{27}^{(3)}=0, & \Sigma_{27}^{(2)}&=-\frac{8192}{\pi^{2}}, & \Sigma_{27}^{(4)}&=180224 .
\end{align*}
\end{theorem}

The conjectured values of the fifth and higher derivative sums are not proved here.

\subsection{Three identities of Guillera and Dougall's bilateral sum}
Guillera \cite[eqs.~(13), (16), (19)]{Guillera} proved by the WZ method that, for $a>0$ and with $y=n+a$,
\begin{align}
\sum_{n\ge0}\frac{(-1)^{n}\poch{a+\half}{n}^{5}}{4^{n}\poch{a+1}{n}^{5}}\,(20y^{2}+8y+1)
&=8a\sum_{n\ge0}\frac{\poch{\half}{n}^{4}}{\poch{a+1}{n}^{4}}(4n+2a+1),\label{eq:G13}\\
\sum_{n\ge0}\frac{(-1)^{n}\poch{a+\half}{n}^{5}}{2^{10n}\poch{a+1}{n}^{5}}\,(820y^{2}+180y+13)
&=128a\sum_{n\ge0}\frac{\poch{a+\half}{n}^{4}}{\poch{2a+1}{n}^{4}}(4n+6a+1),\label{eq:G16}\\
\sum_{n\ge0}\frac{\poch{a+\half}{n}^{3}\poch{a+\frac14}{n}\poch{a+\frac34}{n}}{16^{n}\poch{a+1}{n}^{5}}\,(120y^{2}+34y+3)
&=32a\sum_{n\ge0}\frac{\poch{\half}{n}^{2}\poch{a+\half}{n}^{2}}{\poch{a+1}{n}^{2}\poch{2a+1}{n}^{2}}(4n+4a+1).\label{eq:G19}
\end{align}
By the duplication formula the left-hand sides are $S_{13}(a)$, $S_{14}(a)$, $S_{16}(a)$ up to elementary factors:
\begin{equation}\label{eq:nu}
\begin{gathered}
S_{13}(a)=e^{\pi ia}\nu_{13}(a)\cdot\text{LHS of \eqref{eq:G13}},\qquad
S_{14}(a)=e^{\pi ia}\nu_{14}(a)\cdot\text{LHS of \eqref{eq:G16}},\\
S_{16}(a)=\nu_{16}(a)\cdot\text{LHS of \eqref{eq:G19}},\\
\nu_{13}(a)=\frac{4^{-a}\G(a+\half)^{5}}{\pi^{5/2}\G(a+1)^{5}},\qquad
\nu_{14}(a)=\frac{2^{-10a}\G(a+\half)^{5}}{\pi^{5/2}\G(a+1)^{5}},\\
\nu_{16}(a)=\frac{2^{-4a-\frac12}\G(a+\half)^{3}\G(a+\frac14)\G(a+\frac34)}{\pi^{5/2}\G(a+1)^{5}},
\end{gathered}
\end{equation}
and $\nu_{13}(0)=\nu_{14}(0)=\nu_{16}(0)=1$.

The right-hand sides of \eqref{eq:G13}--\eqref{eq:G19} are the halves $n\ge0$ of very-well-poised bilateral
series. Dougall's ${}_5H_5$ summation theorem (see \cite[(1.1b)]{vanDiejen}, where it is stated in an
equivalent symmetric form, and \cite{Slater}) states that for $\re(1+2w-b-c-d-e)>0$
\begin{multline}\label{eq:5H5}
\sum_{n\in\mathbb{Z}}\frac{\poch{1+\frac w2}{n}\poch{b}{n}\poch{c}{n}\poch{d}{n}\poch{e}{n}}
{\poch{\frac w2}{n}\poch{1+w-b}{n}\poch{1+w-c}{n}\poch{1+w-d}{n}\poch{1+w-e}{n}}\\
=\frac{\G(1+2w-b-c-d-e)\prod_{r}\G(1+w-r)\G(1-r)}{\G(1+w)\G(1-w)\prod_{r<r'}\G(1+w-r-r')},
\end{multline}
where $r$ runs over $b,c,d,e$, the product in the denominator is over the six pairs from $\{b,c,d,e\}$, and
$\poch{x}{-m}=(-1)^{m}/\poch{1-x}{m}$.

\begin{proposition}\label{prop:dougall}
For $a$ in a neighbourhood of $0$,
\begin{align*}
S_{13}(a)&=e^{\pi ia}\Bigl(\frac{8}{\pi^{2}}\cos\pi a+16\,a^{5}\,\nu_{13}(a)M_{13}(a)\Bigr),\\
S_{14}(a)&=e^{\pi ia}\Bigl(\frac{128}{\pi^{2}}\frac{\cos3\pi a}{\cos^{4}\pi a}+4096\,a^{5}\,\nu_{14}(a)M_{14}(a)\Bigr),\\
S_{16}(a)&=\frac{32}{\pi^{2}}\frac{\cos2\pi a}{\cos^{2}\pi a}+256\,a^{5}\,\nu_{16}(a)M_{16}(a),
\end{align*}
where
\begin{gather*}
M_{13}(a)=\sum_{m\ge1}\frac{(2m-a-\half)\poch{1-a}{m-1}^{4}}{\poch{\half}{m}^{4}},\qquad
M_{14}(a)=\sum_{m\ge1}\frac{(2m-3a-\half)\poch{1-2a}{m-1}^{4}}{\poch{\half-a}{m}^{4}},\\
M_{16}(a)=\sum_{m\ge1}\frac{(2m-2a-\half)\poch{1-2a}{m-1}^{2}\poch{1-a}{m-1}^{2}}{\poch{\half}{m}^{2}\poch{\half-a}{m}^{2}} .
\end{gather*}
Here the series $M_j$ converge for $\re a>0$, and $M_j$ extends to a meromorphic function near $a=0$ with a
simple pole at $0$ and $\lim_{a\to0}aM_j(a)=\pi^{2}/2$.
\end{proposition}

\begin{proof}
We treat $S_{13}$; the other two cases are identical in structure. Let $a>0$. The sum on the right of
\eqref{eq:G13} is $(2a+1)$ times the part $n\ge0$ of \eqref{eq:5H5} with $w=a+\half$, $b=c=d=e=\half$
(then $1+w-b=a+1$, $\poch{1+\frac w2}{n}/\poch{\frac w2}{n}=(4n+2a+1)/(2a+1)$ and $1+2w-b-c-d-e=2a$).
For $n=-m<0$ the term of \eqref{eq:5H5} is
\[
\frac{w-2m}{w}\Bigl(\frac{\poch{-a}{m}}{\poch{\half}{m}}\Bigr)^{4}=-\frac{(2m-a-\half)\,a^{4}\,\poch{1-a}{m-1}^{4}}{(a+\half)\poch{\half}{m}^{4}} .
\]
Hence, by \eqref{eq:5H5},
\[
\text{RHS of \eqref{eq:G13}}=8a(2a+1)\,\frac{\pi^{2}\,\G(a+1)^{4}\,\G(2a)}{\G(a+\frac32)\G(\half-a)\G(a+\half)^{6}}+16a^{5}M_{13}(a).
\]
Multiplying the first term by $\nu_{13}(a)$ and simplifying with $2a\G(2a)=\G(2a+1)=4^{a}\G(a+\half)\G(a+1)/\sqrt\pi$,
$(2a+1)/\G(a+\frac32)=2/\G(a+\half)$ and $\G(\half+a)\G(\half-a)=\pi/\cos\pi a$ gives $(8/\pi^{2})\cos\pi a$.
With \eqref{eq:nu} this proves the formula for $a>0$.

By Lemma~\ref{lem:ratio}, the $m$th term of $M_{13}$ equals
$C(a)\bigl(2m^{-1-4a}+r_m(a)\bigr)$ with $C(a)=\pi^{2}/\G(1-a)^{4}$ and $|r_m(a)|\le C'm^{-2-4\re a}$ uniformly on
compact subsets of $\{\re a>-\frac14\}$. Therefore $M_{13}(a)-2C(a)\zeta(1+4a)$ is given by a locally uniformly
convergent series and is analytic for $\re a>-\frac14$, so $M_{13}$ is meromorphic there with a single simple
pole at $a=0$, where $aM_{13}(a)\to2C(0)/4=\pi^{2}/2$. Both sides of the formula are thus analytic near $a=0$
and agree for $a>0$; they agree near $0$.

For $S_{14}$ take $w=3a+\half$, $b=c=d=e=a+\half$ in \eqref{eq:5H5}, and for $S_{16}$ take $w=2a+\half$,
$b=c=\half$, $d=e=a+\half$; in both cases $1+2w-b-c-d-e=2a$, the terms with $n=-m$ are $-a^{4}$ times those of
$M_j$ up to the factors $16/(3a+\half)$ and $4/(2a+\half)$, and the Gamma products reduce to the stated
trigonometric expressions by the duplication and reflection formulas. In each case the $m$th term is
$2C_j(a)m^{-1-4a}(1+O(1/m))$ with $C_j(0)=\pi^{2}$.
\end{proof}

\subsection{Two identities of Au}
\cite[Example~I]{Au} is the identity $V_1(a)-V_2(a)=-V_3(a)$ and \cite[Example~II]{Au} the identity
$W_1(a)-W_2(a)=-W_3(a)$, for generic $a$, where
\begin{align*}
V_1(a)&=\sum_{k\ge0}\frac{(6a+4k+1)\poch{a+\half}{k}^{5}\poch{4a+1}{k}}{(1+2k-2a)(4a+k)\poch{\half-a}{k}\poch{2a+1}{k}^{5}},\\
W_1(a)&=\sum_{k\ge0}\frac{(6a+4k+1)\poch{a+\half}{k}^{4}\poch{2a+\half}{k}\poch{3a+1}{k}}{(2k+1)\poch{\half}{k}(3a+k)\poch{a+1}{k}\poch{2a+1}{k}^{4}},
\end{align*}
and $V_2,V_3,W_2,W_3$ are the sums over $n$ written out in \cite{Au}. Using the duplication formula as in the
proof of Lemma~\ref{lem:311an} one finds
\begin{align*}
V_3(a)&=\frac{S_{27}(a)}{65536\,a^{5}\,\Omega(a)},&
V_2(a)&=\frac{e^{-\pi ia}\,S_{14}(a)}{4096\,a^{5}\,\Omega(a)}\cdot\frac{\G(\half-a)\G(a+\half)}{\pi^{3}},\\
W_3(a)&=\frac{\pi^{11/2}e^{-\pi ia}\Lambda(a)S_{26}(a)}{1536\,a^{5}},&
W_2(a)&=\frac{\pi^{7/2}e^{-\pi ia}\Lambda(a)S_{13}(a)}{16\,a^{5}},
\end{align*}
where
\[
\Omega(a)=\frac{\G(a+\half)^{16}\G(4a+1)}{\pi^{8}\G(2a+1)^{10}},\qquad
\Lambda(a)=\frac{\G(a+1)^{5}\G(2a+1)^{5}}{\G(a+\half)^{10}\G(2a+\half)\G(3a+1)} .
\]
Consequently:

\begin{proposition}\label{prop:au12}
For $a$ in a punctured neighbourhood of $0$,
\begin{align*}
S_{27}(a)&=\frac{16}{\pi^{2}}\,\frac{e^{-\pi ia}S_{14}(a)}{\cos\pi a}-65536\,a^{5}\,\Omega(a)\,V_1(a),\\
S_{26}(a)&=\frac{96}{\pi^{2}}\,S_{13}(a)-\frac{1536\,a^{5}\,e^{\pi ia}\,W_1(a)}{\pi^{11/2}\Lambda(a)} .
\end{align*}
Moreover $V_1(a)-\dfrac{6a+1}{4a(1-2a)}$ and $W_1(a)-\dfrac{6a+1}{3a}$ (the sums over $k\ge1$) are analytic near $a=0$.
\end{proposition}

The last statement follows from Lemmas~\ref{lem:ratio} and~\ref{lem:weier}: in both series the $k$th term is $O(k^{-3})$
uniformly near $a=0$.

\begin{proof}[Proof of Theorem~\ref{thm:partial}]
Write $x=\pi a$. By Proposition~\ref{prop:dougall},
\begin{align*}
S_{13}(a)&=\frac{4}{\pi^{2}}\bigl(1+e^{2ix}\bigr)+8\pi^{2}a^{4}+O(a^{5}),\\
S_{14}(a)&=\frac{128}{\pi^{2}}e^{ix}\Bigl(1-\frac{5x^{2}}{2}-\frac{79x^{4}}{24}\Bigr)+2048\pi^{2}a^{4}+O(a^{5}),\\
S_{16}(a)&=\frac{32}{\pi^{2}}\Bigl(1-x^{2}-\frac{2x^{4}}{3}\Bigr)+128\pi^{2}a^{4}+O(a^{5}),
\end{align*}
because $\cos3x/\cos^{4}x=1-\frac52x^{2}-\frac{79}{24}x^{4}+O(x^{6})$ and $\cos2x/\cos^{2}x=1-\tan^{2}x$.
By Proposition~\ref{prop:au12}, with $\Omega(0)=1$, $\Lambda(0)=\pi^{-11/2}$ and
$\cos3x/\cos^{5}x=1-2x^{2}-\frac{13}{3}x^{4}+O(x^{6})$,
\begin{align*}
S_{27}(a)&=\frac{2048}{\pi^{4}}\Bigl(1-2x^{2}-\frac{13x^{4}}{3}\Bigr)+(32768-16384)a^{4}+O(a^{5}),\\
S_{26}(a)&=\frac{384}{\pi^{4}}\bigl(1+e^{2ix}\bigr)+(768-512)a^{4}+O(a^{5}).
\end{align*}
Now apply \eqref{eq:shift}: $\Sigma_j^{(m)}$ is $m!$ times the coefficient of $a^{m}$. For instance
$\Sigma_{13}^{(4)}=\frac{4}{\pi^{2}}(2\pi)^{4}+24\cdot8\pi^{2}=256\pi^{2}$,
$\Sigma_{14}^{(4)}=\frac{128}{\pi^{2}}\cdot24\cdot(-2)\pi^{4}+24\cdot2048\pi^{2}=43008\pi^{2}$ (the coefficient of
$x^{4}$ in $e^{ix}(1-\frac52x^{2}-\frac{79}{24}x^{4})$ is $-2$),
$\Sigma_{16}^{(4)}=-512\pi^{2}+3072\pi^{2}$, $\Sigma_{27}^{(4)}=-212992+393216$ and
$\Sigma_{26}^{(4)}=6144+6144$. The lower derivatives are read off in the same way.
\end{proof}

\begin{remark}\label{rem:partial}
(i) The constant terms give the known base identities $S_{13}(0)=8/\pi^{2}$, $S_{14}(0)=128/\pi^{2}$,
$S_{16}(0)=32/\pi^{2}$ (Guillera), $S_{26}(0)=768/\pi^{4}$ and $S_{27}(0)=2048/\pi^{4}$ (Au), and the first
derivatives give $\Sigma_{13}^{(1)}=8i/\pi$ and $\Sigma_{14}^{(1)}=128i/\pi$, which were proved by C.~Wei (see
\cite[Remarks~5.13, 5.14]{Sun}).
(ii) The fifth derivative sums require the constant terms of $M_j$ at $a=0$. For example, the imaginary part of
$\Sigma_{13}^{(5)}$ comes out as $1088\pi^{3}$, as conjectured, while the conjectured real part
$-53760\zeta(3)$ is equivalent to
\[
\sum_{m\ge1}\Bigl(\frac{2\pi^{2}}{m}-\frac{(4m-1)\,256^{m}}{2m^{4}\binom{2m}{m}^{4}}\Bigr)=28\zeta(3)-6\pi^{2}\log2,
\]
which we verified to 17 digits but did not prove.
(iii) We verified the WZ pairs behind \eqref{eq:G13} and \eqref{eq:G16} symbolically, and re-derived and
verified the one behind \eqref{eq:G19} (\texttt{verify\_wz\_guillera.py}); \eqref{eq:5H5} was checked numerically
at two generic points. In the arXiv HTML version of \cite[Example~II]{Au} the factor $\poch{\half}{k}$ is missing
from the denominator of $W_1$ (the series as printed there diverges); it is forced by the factor
$\G(k+\frac32)$ in Au's $F(n,k)$, and with it the identity $W_1-W_2=-W_3$ holds numerically to 30 digits.
(iv) $S_{14}$ can also be obtained from \cite[Example~VI]{Au}; the two closed forms agree numerically.
\end{remark}

\subsection{Further partial evaluations (outlines only)}\label{sec:outline}
By the same method we obtained closed forms for $S_{19}$, $S_{24}$, $S_{25}$ and (conditionally) $S_4$. The
formulas are long and are given, with all intermediate checks, in the ancillary scripts; here we only record
the outcome and the sources. \emph{These arguments have been written out only in the scripts, and the
statements below should be regarded as announced rather than proved in this paper.}
\begin{itemize}
\item \emph{Conjecture 5.25} ($g_{25}(x)=(168x^{3}+76x^{2}+14x+1)\G(2x+1)^{7}/(2^{20x}\G(x+1)^{14})$).
Since $f(y+\half)=\frac{\pi^{7}}{64}g_{25}(y)$ for the function $f$ of Section~\ref{sec:311}, the identity
\eqref{eq:Au44} near $a=-\frac14$ involves $S_{25}(2a+\half)$; the continuation of $T(a)$ to that region is
supplied by \eqref{eq:5H5}. The result is
$S_{25}(x)=\frac{32}{\pi^{3}}\frac{1+2\sin\pi x}{(1+\sin\pi x)^{2}}-64x^{3}+O(x^{4})$, which gives
$\Sigma_{25}^{(1)}=0$, $\Sigma_{25}^{(2)}=-64/\pi$ and $\Sigma_{25}^{(3)}=0$.
\item \emph{Conjecture 5.24}. From \cite[Example~VIII]{Au}, \cite[eq.~(1)]{Guillera}, Dougall's bilateral
${}_2H_2$ sum \cite[16.4.17]{DLMF} and Gauss's theorem: $\Sigma_{24}^{(1)}=0$ and $\Sigma_{24}^{(2)}=-12$.
\item \emph{Conjecture 5.19}. From \cite[Example~VII]{Au}, \cite[eq.~(5)]{Guillera}, the ${}_2H_2$ sum and
Gauss's theorem: $\Sigma_{19}^{(1)}=384i/\pi$ and $\Sigma_{19}^{(2)}=-1024$.
\item \emph{Conjecture 5.4}. From \cite[Example~XVI]{Au} along the direction $(a,b,c,d)=(0,x,-3x,0)$ one is led to
\[
S_4(x)=\frac{27}{4\pi^{2}}\Bigl(\frac{6\sqrt3\,\pi}{3-4\sin^{2}\pi x}-\frac{3x^{2}(3x+1)T_4(x)}{D_4(x)}\Bigr)
\]
with explicit $T_4$, $D_4$ (see \texttt{verify\_54.py}), which gives $\Sigma_4^{(1)}=0$ and
$\Sigma_4^{(2)}=-18\sqrt3\,\pi$. However, a polynomial in Au's identity is not printed in \cite{Au}, and we
confirmed the step that depends on it only numerically (at 21 values of $x$, to at least 28 digits).
This case is therefore conditional.
\end{itemize}

\begin{table}[h]
\caption{Status of the conjectures of \cite{Sun} treated in this paper. ``$\le m$'' means that the conjectured
values of $\sum_kg^{(r)}(k)$ are established for $r\le m$.}\label{tab:status}
\begin{tabular}{lll}
\hline
Conjecture & established here & left open\\
\hline
3.9, 3.11, 5.1 & in full (Theorems \ref{thm:39}, \ref{thm:311}, \ref{thm:51}) & --\\
5.13, 5.14, 5.16 & $\le4$ (Theorem \ref{thm:partial}) & fifth derivative\\
5.26, 5.27 & $\le4$ (Theorem \ref{thm:partial}) & fifth to ninth derivatives\\
5.25 & $\le3$ (outline) & fourth to sixth derivatives\\
5.19, 5.24 & $\le2$ (outline) & third to fifth derivatives\\
5.4 & $\le2$ (outline, conditional) & third derivative\\
\hline
\end{tabular}
\end{table}

\section{How this paper was produced}\label{sec:ai}

Nothing in this section is needed for the proofs, but the reader is entitled to know it.

\AuthorBackground\ The results of this paper were not found by the author. They were found and checked by AI
systems, under the author's direction, in the following way.

\begin{enumerate}
\item \emph{Choice of problems.} After \cite{Uzunoglu}, the author asked an AI assistant (Anthropic's Claude,
model \texttt{claude-fable-5-2}, used through the Claude Code application) to continue with the open
conjectures of \cite{Sun}. A table of the 57 conjectures with their status in the literature known to us was
compiled first.
\item \emph{Conjecture 3.9.} On 30 November 2026 OpenAI's model \texttt{gpt-6.2-astra} (Codex command-line
tool), in the course of the run described in \cite{Uzunoglu}, claimed that Conjecture~3.9 follows from
\cite[Theorem~1]{HP}. Claude audited this claim without using that model's code: it re-verified the
Markov--WZ pair of \cite{HP} with its own exact polynomial arithmetic, checked with explicit bounds that
the boundary terms vanish, and derived the coefficient extraction of Section~\ref{sec:39}.
\item \emph{Conjecture 3.11.} The idea of looking at the next Laurent coefficient of \cite[(4.4)]{Au} was
suggested by \texttt{gpt-6.2-astra} on 30 November 2026; the computation and its verification are Claude's.
A further run of \texttt{gpt-6.2-astra} on the same day, which tested a batch search over WZ seeds, produced
no new result and is not used here.
\item \emph{Everything else} (Conjecture~5.1, Section~\ref{sec:partial}, and the elementary evaluation in
Lemma~\ref{lem:K}) was derived by Claude in a single session on 1 December 2026, without the other model. The
approach via parametric identities follows the strategy of K.~C.~Au in \cite{Au}, and all WZ pairs used are
those of \cite{Au}, \cite{Guillera} and \cite{HP}; no new WZ pair was found.
\item \emph{Verification.} For every result Claude wrote a script that tests each link of the argument
numerically with the \texttt{mpmath} library (and, for the WZ pairs, symbolically with exact arithmetic or
\texttt{sympy}). These scripts are included as ancillary files. Several checks failed on their first run;
in every case but two the cause was the numerical method (slowly convergent tails) or a badly chosen test,
not the mathematics. The two exceptions were a factor mis-transcribed from \cite{Au}
(Remark~\ref{rem:partial}(iii)) and a wrong hand estimate of one term in the treatment of Conjecture~5.25,
which was found by a numerical decomposition and corrected.
\item \emph{What was not verified.} The published results used as input, namely \cite[Theorem~1]{HP} (but see
Remark~\ref{rem:HP}), the identities (4.4), (5.1), Lemma~5.1 and Examples I, II, X, XV of \cite{Au} (see
Remark~\ref{rem:51}), the identities (13), (16), (19) of \cite{Guillera} (see Remark~\ref{rem:partial}),
the zero-balanced asymptotic formula \eqref{eq:ES}, Dougall's sum \eqref{eq:5H5} and the Euler sums in
\eqref{eq:euler}, were confirmed numerically but not re-proved. The papers \cite{Au}, \cite{Guillera},
\cite{HP}, \cite{BuhringSrivastava}, \cite{vanDiejen}, \cite{Hoffman} and \cite{Sun} were read in their arXiv
versions; the journal versions were not consulted. The references \cite{EvansStanton}, \cite{Berndt},
\cite{Slater} and \cite{FlajoletSalvy} were not read for this work; the statements attributed to them are
standard and were checked numerically. The conversion of \cite[(1.1b)]{vanDiejen} into the form
\eqref{eq:5H5} was not written out; \eqref{eq:5H5} was checked numerically instead.
\item \emph{Literature search.} On 30 November and 1 December 2026 Claude searched for existing proofs: the
versions of \cite{Sun} (latest: v3), the full texts of the papers citing \cite{Sun} that could be located (among
them the papers settling Section~4 of \cite{Sun}, and \cite{Raghava}), and arXiv listings for 2026. No proof of
the results stated here was found. Sun's MathOverflow question 507600, which contains \eqref{eq:39}, had no
answer on 1 December 2026, and the list of Sun's MathOverflow questions contains none posted after 11 March
2026, hence none for the conjectures of April 2026 treated here (3.11 and those of Section~5); question
457326, linked from \cite{Au}, could not be read. The search was limited, and we cannot exclude that some of
these results are known. They may well be regarded as routine by specialists in the WZ method.
\end{enumerate}

The author directed the work, decided what to do at each stage, and is responsible for this submission. The
author has not verified the proofs line by line independently of the AI systems, and at the time of writing
\textbf{no human mathematician has checked them}.

\end{document}